%% file: main.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=241mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz,fancyhdr}
\definecolor{ink}{HTML}{17354B}
\definecolor{teal}{HTML}{006960}
\definecolor{rust}{HTML}{AA421C}
\definecolor{pale}{HTML}{E8F2F1}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Target Location and the Cost of Estimating Ising Marginals},
 pdfauthor={Yusuke Watanabe},pdfsubject={Finite-time estimation and randomised edge queries}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\atanh}{arctanh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\logit}{logit}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries\color{ink}
Target Location and the Cost of Estimating\\[2pt] Ising Marginals\par}
\medskip
{\large Yusuke Watanabe}
\end{center}
\begin{abstract}
Two lists of sites on the same Ising graph can have identical
marginal probabilities yet require different numbers of heat-bath
updates. For $q$ targets in weakly interacting groups of total size
$V$, the optimal cost with burn-in is of order
$q/\eps^2+V\log(1/\eps)$ for root mean square error $\eps$ at each
site, uniformly over starting states. Independent site choices
attain this order. We allow any scan chosen in advance and any
convex average of each target's own observations.
The matching lower bound assumes bounded fields, sufficiently many
strong neighbours per site and internal couplings that become
nonnegative after spin flips. The upper bound allows arbitrary signs.
An exterior contribution of at most $\eta$ in absolute value to each
local field adds at most $4\eta$ to the error bound, however slowly
the exterior mixes.

We also determine the minimax number of individual coupling queries
in dense groups at a common positive field. In one family, spreading
$m$ targets across $m$ groups raises the optimal number of updates
with burn-in from order $m^{3/2}$ to order $m^2\log m$ at error
$m^{-1/4}$, while the query cost stays of order $m^{3/2}$.
At error $m^{-3/4}$ the query cost depends on the placement, while
both lists require order $m^{5/2}$ updates with burn-in. Even when
all weights incident to the targets are known, simultaneous accuracy
can cost a logarithmic factor because different targets respond to
the same unknown edges.
\end{abstract}
\input{introduction}
\input{updates}
\input{queries}
\input{simultaneous}
\input{comparison}
\input{questions}
\appendix
\input{sampler}
\input{certificates}
\clearpage

\input{references}
\end{document}

%% file: introduction.tex
\section{One graph, two lists}\label{sec:intro}

Take $m$ groups of $m$ spins each. Couple every pair in a group with
strength $3/(4m)$, and give these spins the field $\atanh(1/4)$. To make
the graph connected, join each group to its own gateway by $m$ edges
of strength $3/(4m)$ and join all gateways to a common vertex with
equal positive couplings. Give the gateways and the common vertex field zero.
Consider two lists of $m$ sites.
\begin{itemize}
\item All sites of the first group.
\item One site from each group.
\end{itemize}
We want the plus probability at each listed site. By symmetry all
answers in both lists coincide. Suppose we run one heat-bath chain
and estimate each probability by averaging observations of that spin.
At accuracy $\eps=m^{-1/4}$, the optimal update counts with burn-in are
\[
             \Theta(m^{3/2})\qquad\text{and}\qquad
             \Theta(m^2\log m),
\]
respectively, even if the designer can choose the entire sequence of
updates in advance. The restriction to each spin's own observations
matters. A procedure free to exploit symmetry could estimate one
value and copy it. We also ask how the cost changes when an algorithm
may use the input in any way and the couplings need no longer be equal.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \shift/\kind/\txt in {0/0/{One group},7.55/1/{Four groups}}{
 \begin{scope}[xshift=\shift cm]
 \node[font=\small\bfseries,text=ink] at (3,2.75) {\txt};
 \foreach \j in {0,...,3}{
  \pgfmathsetmacro{\xx}{0.60+1.60*\j}
  \draw[ink!50] (3,2.20)--(\xx,1.47);
  \ifnum\kind=0
    \ifnum\j=0 \fill[pale,rounded corners=3pt] (\xx-0.60,-0.08) rectangle (\xx+0.60,1.12);\fi
  \else
    \fill[pale,rounded corners=3pt] (\xx-0.60,-0.08) rectangle (\xx+0.60,1.12);
  \fi
  \foreach \i in {0,...,3}{
   \coordinate (v\i) at ({\xx+0.38*cos(45+90*\i)},{0.52+0.38*sin(45+90*\i)});
   \draw[ink!35] (\xx,1.47)--(v\i);
  }
  \foreach \i/\k in {0/1,0/2,0/3,1/2,1/3,2/3}{\draw[ink!55] (v\i)--(v\k);}
  \foreach \i in {0,...,3}{
    \draw[ink!65,fill=white] (v\i) circle(2.6pt);
    \ifnum\kind=0
     \ifnum\j=0 \fill[rust] (v\i) circle(3.1pt);\fi
    \else
     \ifnum\i=1 \fill[rust] (v\i) circle(3.1pt);\fi
    \fi
  }
  \draw[ink,fill=white] (\xx,1.47) circle(2.8pt);
 }
 \fill[ink] (3,2.20) circle(3.2pt);
 \end{scope}
}
\end{tikzpicture}
\caption{Four targets (solid circles in the bottom row of groups).
Shading marks the groups that contain a target. The gateways and the
common vertex lie outside the groups. The drawing is schematic.}
\label{fig:groups}
\end{figure}

\subsection{Two costs of a list}

On a finite simple graph with $n$ vertices let
\[
 \pi(\sigma)\ \propto\
 \exp\left(\sum_{\{u,v\}}J_{uv}\sigma_u\sigma_v+\sum_v h_v\sigma_v\right),
 \qquad \sigma_v\in\{-1,1\}.
\]
All parameters are real and finite. Missing edges have weight zero.
For a nonempty set $S$ of $q$ targets put $f_i=\one_{\{\sigma_i=1\}}$
and $\mu_i=\pi f_i$, $i\in S$. The main requirement is
\begin{equation}\label{eq:risk}
           \max_{i\in S}\bigl(\E|\widehat\mu_i-\mu_i|^2\bigr)^{1/2}
                 \le\eps,\qquad 0<\eps\le 0.02 .
\end{equation}
The expectation includes all algorithmic randomness. We fix a small
upper limit on $\eps$ to leave room for the explicit separation
estimates in Sections~\ref{sec:update} and~\ref{sec:queries}.
For a chain this bound must hold for every deterministic starting
configuration. We also study simultaneous accuracy in one run,
\begin{equation}\label{eq:joint}
           \Prob\left(\max_{i\in S}|\widehat\mu_i-\mu_i|\le\eps\right)
                \ge 0.95 .
\end{equation}
In \eqref{eq:risk} we measure the error of each answer over repeated
runs. In \eqref{eq:joint} a run succeeds only if every answer is
accurate. The distinction matters in the experiment of
Section~\ref{sec:confidence}.

A \emph{scan} consists of a positive finite length $L$ and a sequence
of $L$ vertices. Both may be random and may use the entire instance.
The scan is chosen independently of the initial state and the fresh
update randomness. At each step the selected spin is redrawn from its
conditional distribution given all the others. Write $X_t$ for the
configuration after step $t$. We compare two readouts,
\[
 \widehat\mu_i=\frac1L\sum_{t=1}^L f_i(X_t)
 \quad\text{or}\quad
 \widehat\mu_i=\sum_{t=1}^L w_{it} f_i(X_t),
 \qquad w_{it}\ge0,\qquad \sum_t w_{it}=1.
\]
The weights may depend on the scan and instance. The scan and all
weights are jointly independent of the starting state and update coins. The second class includes discarding an initial segment
and looking only after certain updates. Denote the infima of $\E L$
under \eqref{eq:risk} by $T_{\rm all}$ and $T_{\rm wt}$, respectively.
We count updates, with no charge for designing the scan. In particular
a lower bound here applies even to a designer who knows $\pi$.

In the \emph{query} problem the estimator is unrestricted. The values
of specified edges are hidden. One query returns a single weight, which
can be stored. We count queries and allow adaptive choices, arbitrary
computation on known data and independent coins with specified biases.
The cost is the supremum over inputs of the expected number of queries.
We minimise this cost subject to the error criterion on every input,
writing $Q_2$ for \eqref{eq:risk} and $Q_{95}$ for \eqref{eq:joint}.
These are information costs. For example, once all the edges are known,
an exponential sum is free in this model.

\subsection{The role of the occupied groups}

Take disjoint vertex sets $G_1,\ldots,G_b$ that together contain $S$
and each meet $S$. Write
\[
 m_j=|G_j|,\quad q_j=|S\cap G_j|,\quad V=\sum_{j=1}^b m_j,\quad
 \eta=\max_{j,\ i\in G_j}\ \sum_{v\notin G_j}|J_{iv}|.
\]
Both the scan designer and the query algorithm are given the sets
$G_j$ and the target list. There may be edges between groups and
arbitrary additional vertices. In the opening example only groups hit
by the request are included in $V$.
Use natural logarithms. The constants in $\asymp$, $\lesssim$ and
$\gtrsim$ are absolute unless specified otherwise.

\begin{mainthm}[Heat-bath observations]\label{thm:scan}
Suppose $m_j\ge16$, $\eta\le\eps/16$, and in each group
\begin{equation}\label{eq:weak}
           |J_{iv}|\le 3/(4m_j)\qquad (i,v\in G_j).
\end{equation}
For the lower bounds suppose also that in each group
\begin{enumerate}
\item $|h_i|\le1/3$ and each vertex has at least $m_j/2$ internal
neighbours with $|J_{iv}|\ge1/(2m_j)$,
\item a change of spin signs makes all internal couplings nonnegative.
\end{enumerate}
Then
\begin{equation}\label{eq:rate}
 T_{\rm all}\asymp q\eps^{-2}+V\eps^{-1},
 \qquad
 T_{\rm wt}\asymp q\eps^{-2}+V\log(1/\eps).
\end{equation}
The same distribution of independent site choices attains both
orders, with a deterministic burn-in for the second. For a uniform
independent scan of fixed length the optimal order for either readout
is $n\eps^{-2}$. All three upper bounds hold without conditions 1 and 2.
\end{mainthm}

The restriction on signs in the lower bound is internal to each group.
There is no restriction on signs, degrees, field strengths or mixing
outside the groups. The small quantity at the interface is the total
absolute contribution to the field of each internal vertex. For example,
a single gateway of degree $m$ in the opening graph contributes only
$3/(4m)$ at each site. The accuracy condition then reads $\eps\ge 12/m$.

There are two reasons for the additive structure of \eqref{eq:rate}.
A spin that has been refreshed only a few times still fluctuates, even
when it is read many times. In addition, updating a target transmits
some of the initial configuration back to it from its neighbours.
The first cost is paid per target. The second can be shared by all
targets in the same group.

\subsection{What can be learnt by reading the weights?}

For the query results take $m_j\ge128$ and the same interface condition.
All data except the internal weights are public and fixed. At every
vertex of a group set $h_i=h=\atanh(1/4)$. Each unordered pair
$\{u,v\}$ in $G_j$ carries an unknown weight $a_{uv}/m_j$. Choose one of
\[
              \{0.05,0.75\},\qquad [0.05,0.75],\qquad [-0.75,0.75]
\]
as the common allowed set for all $a_{uv}$. A \emph{target row} is the row
of this group's coupling matrix indexed by a requested site.
We take the worst case over all fixed assignments of these weights.
We use random inputs only to prove lower bounds, and these inputs
use just the two positive endpoints.

\begin{mainthm}[Coordinatewise error]\label{thm:queries}
In this query model,
\begin{equation}\label{eq:q2}
   Q_2\asymp\sum_{j=1}^b
   \left(q_j\min\{m_j,\eps^{-2}\}+\min\{m_j^2,\eps^{-2}\}\right).
\end{equation}
\end{mainthm}

The first term charges for the target rows. The second charges
once per occupied group for information shared by its rows. If $\eps^{-2}\le m_j$ throughout, $Q_2$ has
order $q/\eps^2$. If $\eps^{-2}$ lies between $m_j$ and $m_j^2$,
one can store each requested row and reuse the same random column
samples for all these rows.

\begin{mainthm}[Simultaneous accuracy]\label{thm:joint}
Take equal sizes $m_j=m$, with $b\le m$, and let
$\Lambda_d=\eps^{-2}\log(d+1)$. For all sufficiently large $m$,
\begin{equation}\label{eq:q95}
       Q_{95}\asymp q\min\{m,\Lambda_q\}+
                         \sum_{j=1}^b\min\{m^2,\Lambda_{bq_j}\}.
\end{equation}
In particular, when $m\eps^2\ge\log(q+1)$,
$Q_{95}\asymp q\eps^{-2}\log(q+1)$.
\end{mainthm}

The first logarithm pays for accuracy at $q$ targets. The second
has two sources. One must distinguish changes in $b$ groups. Even
in a single group, the $q_j$ target rows can respond differently
to perturbations of the same set of unknown edges. For example, with
one group, $q=\lfloor m^{1/4}\rfloor$ and $\eps=m^{-3/4}$,
$Q_2\asymp m^{3/2}$ while $Q_{95}\asymp m^{3/2}\log m$.
Both worst-case orders persist if all target rows are disclosed for
free. In Section~\ref{sec:unseen} we may restrict the second experiment to
the $\Theta(m^2)$ pairs of non-targets. In Section~\ref{sec:probe}
the selected rows then comprise all $q$ targets, so again only
non-target pairs are random. The original upper bounds still apply.

\begin{corollary}[Two lists at two precisions]\label{cor:two}
In the opening example, keep the external graph fixed and let the
internal coefficients range over the two positive endpoints. The
worst-case costs have the following orders as $m$ grows. In each pair
of columns the $m$ targets lie in one group or one per group.
\begin{center}
\small
\upshape
\begin{tabular}{@{}lcc@{\qquad}cc@{}}
\toprule
 &\multicolumn{2}{c}{$\eps=m^{-1/4}$}
 &\multicolumn{2}{c}{$\eps=m^{-3/4}$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Cost & One group & One per group & One group & One per group\\
\midrule
Updates, all times & $m^{3/2}$ & $m^{9/4}$ & $m^{5/2}$ & $m^{11/4}$\\
Updates, optimised weights & $m^{3/2}$ & $m^2\log m$ & $m^{5/2}$ & $m^{5/2}$\\
Queries, coordinatewise & $m^{3/2}$ & $m^{3/2}$ & $m^2$ & $m^{5/2}$\\
Queries, simultaneous & $m^{3/2}\log m$ & $m^{3/2}\log m$
 & $m^2$ & $m^{5/2}\log m$\\
\bottomrule
\end{tabular}
\end{center}
The update lower bounds already hold on the single homogeneous
input with every internal coefficient equal to $0.75$.
\end{corollary}
\begin{proof}
Both lists have $q=m$. The first has $b=1$, $q_1=m$ and $V=m$.
The second has $b=m$, $q_j=1$ and $V=m^2$. At either precision
$\eps\ge12/m$ for sufficiently large $m$. Apply the upper bounds
of Theorem~\ref{thm:scan} to all inputs and its lower bounds to the
homogeneous one. Substitute the same parameters in
\eqref{eq:q2} and \eqref{eq:q95}. For the query lower bounds we can
disclose the unoccupied groups. For the upper bounds the algorithm
of Section~\ref{sec:queries} ignores them.
\end{proof}

Compare the last three rows. At the coarser precision, spreading the
targets raises the cost of burn-in, while the query algorithm can
sample each target separately. At the finer precision, repeated
updates of the targets dominate even for the scattered list. For the
concentrated list, one pass over the $\binom m2$ internal edges
determines all $m$ isolated marginals, each within $2\eta$ of its
target. For the scattered list, each group incurs its own sampling cost.
Section~\ref{sec:locations} tests the cost of sharing on a finite
graph while keeping the answers fixed.

\subsection{Why dense groups?}\label{sec:motivation}

When each of $m$ neighbours contributes at most $3/(4m)$, their
combined influence is contractive. Yet after a target is refreshed,
the untouched neighbours can still transmit an order-one effect of
the initial state. This allows us to measure the cost of forgetting
that state in a region with no slow internal mixing. The same scaling
makes a single coupling relatively uninformative and lets many weak
couplings affect several answers together. The two models then ask
which part of the work a list can share.

\subsection{Related work and organisation}

Levine and Casella \cite{LC} optimise random scans using asymptotic
variance. Mitliagkas and Mackey \cite[Theorem~8]{DoGS} bound weighted
total variation after a scan. Joulin and Ollivier \cite{JO} and
Rudolf \cite{Rudolf} study finite-time errors of empirical averages
and the choice of burn-in. Our earlier work \cite{signs} asks how
access to coupling signs affects the time to mix the full chain.
Here a fully informed designer chooses the scan for one list of
observables. Section~\ref{sec:update} shows what every such scan
must pay for that list, then constructs one attaining the bound.

Chen, Peng and Liu \cite{CPL} select a region around a query by
bounding the influence of the exterior. Local sampling algorithms
\cite{LWY,LWYZ} draw from a prescribed marginal by inspecting part
of the input. We ask how many weights must be inspected to estimate
a list of probabilities when all the estimates may reuse the same
observations. Appendix~\ref{sec:sampler} adapts the coin construction
of Liu, Wang, Yin and Zhou \cite{LWYZ} to unequal, signed couplings.
Section~\ref{sec:queries} combines this exact sampler with a
finite-volume mean-field estimate and sensitivity lower bounds.

In randomised query complexity, Blais and Brody
\cite[Theorem~2 and Corollary~3]{BB} show how an extra logarithmic
factor can arise in the expected cost of computing many copies of a
Boolean function on disjoint inputs. Our outputs
depend on overlapping sets of edges in one Gibbs law.
Section~\ref{sec:joint} embeds many separate tests in these marginals
and uses orthogonal rows to detect one perturbation among many.
Section~\ref{sec:comparison} returns to finite instances and tests when
it pays to share a random walk. The quantitative guarantees used for
the timings appear in Appendix~\ref{sec:cert}.

%% file: updates.tex
\section{How many times must the chain update?}\label{sec:update}

For the lower bounds we condition on the entire scan, including its
length and the readout weights. The heat-bath coins remain independent.
We average over the scan before invoking the error guarantee.
In each group, flip spin signs to make the internal couplings
nonnegative. A target that is flipped has its estimate and its mean
replaced by their complements, with unchanged absolute error.

\subsection{Removing the exterior for a lower bound}

Fix a group $G$ of size $m$. Its \emph{isolated law} keeps the original
fields and internal interactions, and deletes all external edges.
In its isolated chain we perform the prescribed updates inside $G$ and
hold at all other times. The next observation uses no sign condition.

\begin{lemma}[Interface error]\label{lem:cut}
Couple the full and isolated chains from the same spins in $G$, with
the same update uniforms in $G$. At any time and any vertex of $G$
the probability of a disagreement is at most $2\eta$. Also
$|\mu_i-\mu_i^0|\le2\eta$, where $\mu_i^0$ is the isolated probability.
\end{lemma}
\begin{proof}
The plus probability at field $x$ is $(1+\tanh x)/2$, with derivative
at most $1/2$. The exterior contributes at most $\eta/2$ to an
update discrepancy. One disagreeing neighbour $v$ contributes at most
$|J_{iv}|$. Thus the largest discrepancy probability $d$ bounds the
new one by $\eta/2+3d/4$. This proves the first assertion by induction.
For the second, fix the exterior spins and compare the two equilibrium
laws inside $G$. Use uniform random updates on $G$ and pass to the
limit in the first assertion with this frozen exterior. Each finite
chain is irreducible and aperiodic. Average over the true exterior law.
\end{proof}

\subsection{Repeated readings of the same spin}

Let $N_i$ count the updates at target $i$ in the scan. Repeated readings
between updates can carry arbitrary weights. We use an absolute-error
lower bound so that Lemma~\ref{lem:cut} costs only $2\eta$.

\begin{lemma}[Refreshes]\label{lem:refresh}
Start the isolated chain at independent fair spins. Conditional on
the scan, for every constant $u$ and every allowed weighted readout $F$
of the spin indicator at $i$,
\[
                   \E|F-u|\ge \frac{1}{10\sqrt{3(N_i+1)}}.
\]
\end{lemma}
\begin{proof}
There are $K=N_i+1$ holding intervals, including the initial interval,
possibly of zero weight. Their weights $a_1,\ldots,a_K$ sum to one.
Represent the initial spin and each refresh at $i$ by independent
uniforms, with larger values favouring plus. Write $B_k$ for the fair
sign indicating the upper or lower half of uniform $k$.

Fix the other signs and couple the two choices of $B_k$ by shifting
the uniform by $1/2$. Before interval $k$ the two histories agree.
Throughout the interval, the expected difference of the indicators is
at least $1/5$. Indeed, both conditional probabilities are at least
$1/10$, since the absolute field is at most $1/3+3/4$.
For a threshold with plus probability $p$, the difference between the
two halves is $2\min(p,1-p)$. For the initial spin it is one. Later
contributions are nonnegative by monotonicity of the internal heat baths.
Consequently
\[
          \E[F\mid B]-\tfrac1{10}\sum_k a_k B_k
\]
is coordinatewise nondecreasing. Its covariance with
$\operatorname{sign}(Z)$, $Z=\sum_k B_k$, is nonnegative.
Here $\operatorname{sign}(0)=0$. The covariance assertion for independent
bits follows by conditioning on the last bit and induction, starting
with the two-point identity.
Symmetry gives $\E\operatorname{sign}(Z)=0$, so exchangeability yields
\[
 \E|F-u|\ge \E[(F-u)\operatorname{sign}(Z)]
      \ge \frac{\E|Z|}{10K}\ge \frac1{10\sqrt{3K}}.
\]
The last step uses $\E Z^2=K$, $\E Z^4\le3K^2$ and H\"older's inequality.
\end{proof}

A guarantee from every start also holds for a random start independent
of the scan. Apply the lemma with $u=\mu_i$, and transfer the
readout by Lemma~\ref{lem:cut}. Since absolute error in expectation
is bounded by root mean square error, Jensen's inequality gives
\[
        \tfrac98\eps\ge\eps+2\eta
           \ge\frac{1}{10\sqrt{3(1+\E N_i)}} .
\]
As $\eps\le 0.02$, this requires $\E N_i\gtrsim\eps^{-2}$ at each
target. Summation proves $\E L\gtrsim q\eps^{-2}$.
For a uniform scan with deterministic horizon this argument uses
$\E N_i=L/n$. The same conclusion holds if the horizon is random
and drawn independently of the uniform sequence.

\subsection{An initial discrepancy survives a prescribed scan}

A complete sweep touches every site. A lower bound based solely on
sites never touched would therefore say little about a second sweep.
The following argument starts afresh after each small fraction of a sweep.

\begin{lemma}[A group keeps a discrepancy]\label{lem:epochs}
Start two isolated chains from all plus and all minus, in the gauge
chosen above. Use the same uniforms. After $l$ updates in the group,
the disagreement probability at every site is at least
\[
             \gamma e^{-a l/m},\qquad
             \gamma=1/18,\qquad a=16\log18.
\]
\end{lemma}
\begin{proof}
The chains stay ordered. Partition the prescribed local sequence into
pieces of $\lfloor m/8\rfloor$ updates, allowing a shorter final piece.
If all sites have disagreement probability at least $d$ at the start
of a piece, each update has at least $3m/8$ of its strong neighbours
untouched in the piece. Their disagreement probabilities are still
at least $d$. On the possible field interval,
$\sech^2(1/3+3/4)>0.30$. The mean value theorem for the plus
probability, and the field difference $2J_{iv}$ per disagreement,
give an updated disagreement probability of at least
\[
              0.30\cdot\frac{3m}{8}\cdot\frac{1}{2m}\,d
                   \ge\gamma d.
\]
The bound holds throughout the piece, including at a repeatedly
updated site. The number of pieces is at most $1+16l/m$.
\end{proof}

Let $L_j(t)$ count the updates in $G_j$ through step $t$ and
$L_j=L_j(L)$. Choose one target in each group. Compare two full
starts, plus and minus in the group, and the corresponding isolated
starts. The difference of expected full readouts is at most $2\eps$.
Replacing them by isolated readouts costs at most $4\eta$ in total.
For every realised schedule the isolated difference has a fixed sign
and all weights are nonnegative. Lemma~\ref{lem:epochs} therefore gives
\[
       \tfrac94\eps\ge 2\eps+4\eta
            \ge \gamma\,\E e^{-aL_j/m_j}
            \ge\gamma e^{-a\E L_j/m_j}.
\]
As $4\gamma/(9\cdot 0.02)>1$, this implies
$\E L_j\gtrsim m_j\log(1/\eps)$. Summing proves the second
lower bound for $T_{\rm wt}$.

When all steps count equally, keep the bound at each time $t$.
Average the inequalities over groups with weights $m_j/V$.
Conditional on the scan, convexity and $\sum_j L_j(t)\le t$ give
\begin{equation}\label{eq:alltimes}
 \tfrac94\eps\ge\gamma\,\E\left[\frac1L\sum_{t=1}^L e^{-at/V}\right]
      \ge\frac{\gamma e^{-a/V}}{1+a\E L/V}.
\end{equation}
For the second inequality compare the sum with an integral from
$0$ to $L$, use $(1-e^{-z})/z\ge1/(1+z)$, and apply Jensen.
Since $V\ge16$, this gives $\E L\gtrsim V/\eps$ for all sufficiently
small $\eps$. For the remaining compact interval of accuracies the
lower bound for $T_{\rm wt}$ suffices. Together with
Lemma~\ref{lem:refresh} this proves both lower bounds in
Theorem~\ref{thm:scan}.

\subsection{One allocation for both upper bounds}

We give a finite-time bound that keeps the exterior in motion. In
particular the weak interaction with the exterior will enter the error
linearly, even when its correlation time is very large.

Choose sites independently with probabilities $p_v>0$, discard $D$
updates and average the next $T$ post-update indicators. We now
condition only on the past. At each step both the choice of site and
the heat-bath coin are fresh. On a group
$G$ of size $m$ let $C$ be a symmetric nonnegative matrix dominating
$|J_{uv}|$ there, with maximum row sum $c<1$. Set
\[
 W=(I-C)^{-1} e_i,\quad p_0=\min_{v\in G}p_v,\quad
 H_i=\sum_{v\in G} W_v/p_v,\qquad R_i=\sum_{v\in G} W_v^2/p_v.
\]
For the next bound take $c=3/4$. Write $\|Z\|_2=(\E Z^2)^{1/2}$.

\begin{proposition}[A moving exterior]\label{prop:moving}
Uniformly over starting configurations,
\begin{equation}\label{eq:moving}
 \|\widehat\mu_i-\mu_i\|_2
 \le 4\eta+
     \min\{H_i/T,e^{-D p_0/4}\}
      +\sqrt{(D+T)R_i}/T .
\end{equation}
\end{proposition}
\begin{proof}
Write $P$ for the isolated single-step kernel, holding when the chosen
site is outside. For a function $g$ on the group write $d_v(g)$ for
the largest absolute change when only coordinate $v$ changes, and put
$D_p=\operatorname{diag}(p_v:v\in G)$. Coupling two updates gives the
componentwise bound
\[
 d(Pg)\le Kd(g),\qquad K=I-D_p+C D_p,\qquad
 \sum_{\ell\ge0}K^\ell e_i=D_p^{-1}W .
\]
Indeed an update at the differing site erases the discrepancy, while an
update at $u$ adds at most $C_{vu}d_u(g)$. Column sums of $K$ are at
most $1-p_0/4$. Summing coordinate oscillations and comparing with the
isolated law bounds the isolated bias by the minimum in
\eqref{eq:moving}.

Let $I_T=\{D+1,\ldots,D+T\}$ and
$g_t=\sum_{s\in I_T,\ s\ge t}P^{s-t} f_i$. Regard $g_t$ as a function
of the internal spins of the full chain. Telescoping gives
\[
 \sum_{s\in I_T}f_i(X_s)-\sum_{s\in I_T}P^s f_i(X_0)
        =\sum_{t=1}^{D+T}\big[g_t(X_t)-Pg_t(X_{t-1})\big].
\]
After subtracting conditional means, the terms on the right are
martingale differences. Each conditional variance is at most the
conditional mean square change from $g_t(X_{t-1})$. Since
$d(g_t)\le \sum_{\ell\ge0}K^\ell e_i=D_p^{-1}W$, this is at most
$\sum_v p_v d_v(g_t)^2\le R_i$. The sum of the absolute conditional
means before centring is bounded by
\[
 \frac{\eta}{2}\sum_{t=1}^{D+T}\sum_v p_v d_v(g_t)
 \le \frac{\eta}{2}\sum_{s\in I_T}
              \sum_{\ell=0}^{s-1}\sum_v p_v(K^\ell e_i)_v
 \le 2\eta T .
\]
Here the actual plus probability differs from the isolated one by
at most $\eta/2$. We then interchange the sums over $s$ and $t$.
The final bound uses $\sum_v W_v\le4$. Divide by $T$, add the
equilibrium error from Lemma~\ref{lem:cut}, and use orthogonality.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:scan}]
Use the following mixture of uniform distributions, with $U_A$
denoting the uniform law on $A$ and $\mathcal V$ the whole vertex set.
\begin{equation}\label{eq:allocation}
           p=\tfrac12 U_{\mathcal V}+\tfrac14 U_S
               +\tfrac18 U_{\bigcup_j G_j}+\frac1{8b}\sum_j U_{G_j}.
\end{equation}
The last two terms allocate mass by size and by group, respectively.
For a target in $G_j$ take $C_{uv}=3/(4m_j)$ including the diagonal.
Then $W=e_i+(3/m_j)\one$. The first three summands in
\eqref{eq:allocation} give $H_i=O(q+V)$ and $p_0\ge1/(8V)$.
For $R_i$ the last term ensures that even a small group gets enough
updates.
\[
 R_i\le 2/p_i+(18/m_j^2)\sum_{v\in G_j}1/p_v
        \le8q+144b\le152q.
\]
With $D=0$, take $T$ a sufficiently large constant times
$q/\eps^2+V/\eps$. For the weighted readout take $D$ of order
$V\log(1/\eps)$ with a sufficiently large constant, and take
$T\ge D$ of order $D+q/\eps^2$. In both cases
$4\eta\le\eps/4$ leaves room for the two other terms.
For a uniform scan, $H_i\le4n$ and $R_i\le16n$ suffice without
burn-in.
\end{proof}

%% file: queries.tex
\section{The price of reading couplings}\label{sec:queries}

The heat-bath scan shared the work of forgetting the initial spins
in a group. With direct access to couplings, a different question
arises. When can a single draw in a group serve every target there?
The answer depends on the cost of obtaining the target rows.

By Lemma~\ref{lem:cut}, solving the isolated problems to accuracy
$7\eps/8$ suffices. Conversely, a solution for the full system is an
estimate for the isolated problems to accuracy
\begin{equation}\label{eq:slack}
                          e=9\eps/8.
\end{equation}
Both statements hold for either loss. This reduction also explains
why no hypothesis on the susceptibility of the exterior is needed.

\subsection{Reusing samples of a column}\label{sec:share}

Work in one isolated group of size $m$. Write $A=(a_{iv}/m)$ with zero
diagonal, $c=3/4$, $U_i=\E\sigma_i$ and $f(x)=\tanh(h+x)$.
Here and below expectations for an isolated spin use the exact Gibbs law.

\begin{lemma}\label{lem:mf}
For either sign of the interactions,
\[
                 |U_i-f((AU)_i)|\le 0.9/m .
\]
If all interactions are nonnegative, then
$1/4\le U_i\le f((AU)_i)<0.63$.
\end{lemma}
\begin{proof}
Put $C=(c/m)\one\one^{\mathsf T}$. Changing field $h_v$ by $z$
changes the plus probabilities by at most
$|z|(I-C)^{-1}e_v/2$ componentwise. Indeed, in a stationary coupling
using common heat-bath uniforms the vector of discrepancy probabilities
satisfies $d\le Cd+|z|e_v/2$. Such a coupling exists by finiteness,
and uniform site choice cancels from the stationary inequalities.
Differentiating magnetisations gives
$|\Cov(\sigma_u,\sigma_v)|\le (I-C)^{-1}_{uv}$.
The row sums of this inverse are four. Thus
$\Var((A\sigma)_i)\le4c^2/m$. Apply Taylor's formula to
$U_i=\E f((A\sigma)_i)$, using $\sup|f''|/2<0.4$.

For nonnegative couplings the magnetisation at any site is at least
the hyperbolic tangent of its own field. To see this, remove that
field first. The remaining magnetisation is nonnegative by expanding
each interaction and field factor as a positive constant times
$1+\tanh(J_{uv})\sigma_u\sigma_v$ or $1+\tanh(h_v)\sigma_v$ and
summing spins. Restoring the field gives the claim. In particular
$(AU)_i\ge0$. A tangent to $\tanh$ at any $x\ge h$ majorises it on
$[h-c,h+c]$. This follows by concavity on the positive part.
On the negative part the difference is concave, and at $h-c$ the
smallest such tangent takes the value $1/4-15c/16>\tanh(h-c)$.
The tangent at $h+(AU)_i$ proves the one-sided bound. With
$u=\max U_i$ we have $u\le f(cu)$, and $f(0.63c)<0.63$ with
Lipschitz constant $c$ for $u\mapsto f(cu)$.
\end{proof}

We use the exact local sampling result in Lemma~\ref{lem:sample}
of Appendix~\ref{sec:sampler}. Each call draws one specified isolated
spin with a bounded expected number of edge queries, uniformly in $m$.
The constants are immaterial for the query orders.

\begin{proof}[The upper bounds in Theorems~\ref{thm:queries}
and~\ref{thm:joint}]
Let $B=\eps^{-2}$ for coordinatewise error and
$B=\Lambda_q$ for simultaneous accuracy. Set $B_j=B$ for coordinatewise
error and $B_j=\Lambda_{bq_j}$ for simultaneous accuracy. In each group
do the following.
\begin{enumerate}
\item If $B\le m$, draw each requested spin separately and average its
indicators over $\lceil C B\rceil$ independent draws, for a sufficiently
large absolute $C$.
\item If $m<B$, $B_j<m^2$ and $\eps\ge2/m$, read all requested rows.
For each of $\lceil C B_j\rceil$ independent draws choose a uniform
column $v$ and sample $\sigma_v$.
Return at every requested $i$ the probability
\[
        \frac{1+f(\overline Z_i)}{2},
        \qquad Z_i=a_{iv}\sigma_v ,
\]
where the bar averages the same draws for the whole group. The
expectation of $Z_i$ is $(AU)_i$. The probability map is
$1/2$-Lipschitz and the deterministic error of this substitution is
at most $0.45/m\le 0.225\eps$.
\item Otherwise read the entire group and sum the finite Gibbs law.
This costs $O(B_j)$ queries since $B_j\gtrsim m^2$ in this case.
\end{enumerate}
For the first two cases the sampling error is at most $\eps/2$ in
root mean square by bounded variance.
For simultaneous accuracy, Hoeffding's inequality at the same
tolerance gives failure probability at most $0.05/q$ per coordinate
in case 1 and $0.05/(bq_j)$ in case 2. The choice of case 1 is common to all groups for
simultaneous accuracy, as $m$ is then fixed. Add the interface
error $\eps/8$ and take a union bound when required.
The expected query costs per group are respectively
$O(q_j B)$, $O(q_jm+B_j)$ and $O(m^2)$. This proves the claimed upper
bounds, including for signs unknown before the queries.
\end{proof}

\subsection{Two sensitivities in the same marginal}

For the lower bounds restrict to $0.05\le a_{uv}\le 0.75$. Recall that $\mu_i^0$
is the isolated plus probability. The derivatives in the following
lemma refer to a single undirected coefficient, including both symmetric
matrix entries.

\begin{lemma}\label{lem:sens}
There are absolute positive constants $c_1,C_1$ such that
\begin{align}
 \frac{(1-0.63^2)\cdot 0.24}{2m}
     &\le \partial_{a_{iv}}\mu_i^0\le C_1/m,\label{eq:first}\\
 c_1/m^2 &\le \partial_{a_{uv}}\mu_i^0\le C_1/m^2,\qquad i\notin\{u,v\}.
                  \label{eq:second}
\end{align}
\end{lemma}
\begin{proof}
The derivative is $\Cov(\sigma_i,\sigma_u\sigma_v)/(2m)$.
For an incident edge this equals
\[
 \frac{1-U_i^2}{4m}
 \left(\E[\sigma_v\mid\sigma_i=1]+\E[\sigma_v\mid\sigma_i=-1]\right).
\]
Both conditional means exceed $0.24$ since the fields after conditioning
are at least $h-c/m$ and $m\ge128$. Indeed, after pinning $i$
the remaining couplings are nonnegative. Removing and restoring the
field at $v$ as in Lemma~\ref{lem:mf} bounds its mean below by
$\tanh(h-c/m)>0.24$. Use $U_i<0.63$ in the original group.

For a nonincident edge take independent samples $\sigma,\sigma'$ and
condition on the set $D$ where they disagree. On $D$ and its complement
the first copy then has independent Gibbs laws with doubled interactions,
zero fields on $D$ and doubled fields on $D^c$. Use the identity
\[
 \Cov(\sigma_i,\sigma_u\sigma_v)=
 \tfrac12\E[(\sigma_i-\sigma'_i)
              (\sigma_u\sigma_v-\sigma'_u\sigma'_v)] .
\]
Only $i\in D$ and exactly one of $u,v$ in $D$ contribute. For
$i,u\in D$, $v\notin D$, the conditional contribution is
$2\E_D[\sigma_i\sigma_u]\E_{D^c}[\sigma_v]$.
It is at least $2\tanh(0.10/m)\tanh(2h)$, by the same expansion as
above with the edge $iu$ first removed and then restored. The other
case gives the same bound. These membership events have probabilities
bounded below by a positive constant since the single-spin conditional
probabilities of either sign in the original copies are bounded below.
This proves the second lower bound.

Finally a change of size $z$ in $a_{uv}$ perturbs the two endpoint
conditionals by at most $|z|/(2m)$ each. As in Lemma~\ref{lem:mf} the
effect on all plus probabilities is bounded by
$|z|(I-C)^{-1}(e_u+e_v)/(2m)$. Use
$(I-C)^{-1}=I+(3/m)\one\one^{\mathsf T}$.
\end{proof}

\subsection{Unseen bits and mean square error}\label{sec:unseen}

Consider $D_0$ distinct edges associated with one output. Suppose each
change from $0.05$ to $0.75$ increases that output by at least
$\beta/D_0$, uniformly in the other coefficients. Associate disjoint
sets of edges with the different outputs used in this argument.
For each such set take
\[
             K=\min\{D_0,\lfloor\beta^2/(32e^2)\rfloor\}.
\]
When $K\ge1$, divide the edges into $K$ nearly equal bundles. Each
bundle is controlled by an independent fair bit which sets all its
coefficients to the same endpoint. All other coefficients outside
the experiment are fixed. Choose the prior independently across sets.

Condition on the transcript including the algorithm's own randomness.
The bits of untouched bundles remain independent and fair, since
neither the choices nor the stopping decision on this transcript
depend on them. Changing one such bit moves its associated output by
at least $\beta/(2K)$, since a bundle has at least $D_0/(2K)$ edges.
For each unread bundle, the conditional inner product of the true
output with its fair sign is half the difference of the two conditional
means, hence at least $\beta/(4K)$. The $U$ unread signs in this set
are orthonormal and centred. Projection onto them bounds the
conditional variance below by $U\beta^2/(16K^2)$. The conditional mean is the
best square-loss estimate from the transcript. Consequently
$\E U\le16K^2 e^2/\beta^2\le K/2$. At least $K/2$ queries are needed
in expectation in this set alone.

\begin{proof}[Lower bound in Theorem~\ref{thm:queries}]
In each group select $\min(q_j,\lfloor m/32\rfloor)$ representatives
among the targets. Associate with each representative its edges to
all nonrepresentatives. These sets are disjoint. By \eqref{eq:first}
we may take
\[
 \beta=0.048< 0.70\cdot(31/32)\cdot(1-0.63^2)\cdot 0.24/2 .
\]
When $K=0$ use one fair bit for all these edges. The conditional
variance if it is unread is at least $\beta^2/4$, so the chance of
reading it is at least $1-4e^2/\beta^2$, bounded away from zero
even at $\eps=0.02$. Thus the row experiment costs at least a constant
times $\sum_j q_j\min(m_j,\eps^{-2})$.

In a second experiment choose just one target per group and use all
edges missing this target. By \eqref{eq:second} we can take an
absolute $\beta>0$ with $D_0\asymp m^2$. This costs at least a
constant times $\sum_j\min(m_j^2,\eps^{-2})$ whenever $K\ge1$.
If the chosen constant gives $K=0$, then $\eps^{-2}$ is bounded
by an absolute constant and the row bound covers this term.
Each prior lower bounds the worst-case expected cost. Taking their
maximum proves the sum bound up to a factor two, using
\eqref{eq:slack} throughout.
\end{proof}

%% file: simultaneous.tex
\section{All coordinates in the same run}\label{sec:joint}

An estimator of $q$ probabilities may correlate its errors. To see
why a logarithmic cost persists, we construct three tests that any
estimator satisfying \eqref{eq:joint} must pass.
The first two assign disjoint sets of edges to independent hidden
signs, although each marginal may depend on several signs. The third
hides a single index per group in edges shared by several targets.

\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Section & What must be distinguished & Lower bound up to constants\\
\midrule
\ref{sec:rows} & One sign per selected target row
      & $q\min\{m,\Lambda_q\}$\\
\ref{sec:groups} & One sign per occupied group
      & $b\min\{m^2,\Lambda_b\}$\\
\ref{sec:probe} & Which row responds in each group
      & $\sum_j\min\{m^2,\Lambda_{q_j}\}$\\
\bottomrule
\end{tabular}
\end{center}
Each test gives a lower bound on the same worst-case cost, so we
can take their maximum, within a factor three of their sum. Since
$\log(bq_j+1)$ lies between the maximum and the sum of
$\log(b+1)$ and $\log(q_j+1)$, the last two bounds together
give the group term of \eqref{eq:q95}.

\begin{lemma}[Recovering all signs]\label{lem:signs}
Let $s$ independent fair signs $\theta_i$ control disjoint sets of
independent bits, conditional on the signs. Each fresh bit of set $i$
has success probability $1/2+d\theta_i$, where $0<d\le 0.49$.
If a procedure recovers the vector with probability at least $0.94$,
its expected number of queries is $\gtrsim s\log(s+1)/d^2$.
\end{lemma}
\begin{proof}
Given the transcript including the private coins, the posterior
factorises. A fresh answer contributes a likelihood factor involving
only its own sign. The choice of query, repeated answers and stopping
contribute no further information. Let $L_i$ be the posterior log odds
of sign $i$ and $e_i=(1+\exp|L_i|)^{-1}$. The maximum conditional
success probability is $\prod_i(1-e_i)$. With probability at least
$0.88$ this product is at least $1/2$. On that event $\sum_i e_i\le\log2$,
and Jensen's inequality applied to $e_i\ge e^{-|L_i|}/2$ gives
\[
                \sum_i|L_i|\ge s\log\frac{s}{2\log2}.
\]
The conditional expectation of $\theta_i L_i$ is
$|L_i|\tanh(|L_i|/2)\ge |L_i|-2$ and is nonnegative. Thus
$\E\sum_i\theta_i L_i\gtrsim s\log(s+1)$ for large $s$. For bounded
$s$ use $\E e_i\le 0.06$, giving $|L_i|\ge\log4$ with probability
at least $0.70$ at each $i$.

Conditional on the true signs and the past, each fresh query contributes
in expectation
$2d\log((1/2+d)/(1/2-d))=O(d^2)$ to the signed sum of log odds.
Sum over the finitely many possible fresh queries, ignoring repeats.
\end{proof}

\subsection{Testing the incident rows}\label{sec:rows}

First assume
\begin{equation}\label{eq:wide}
                     m\eps^2\ge C_0\log(q+1)
\end{equation}
for a sufficiently large absolute $C_0$. In each group choose
$\min(q_j,\lfloor\kappa m\rfloor)$ representatives with a small fixed
$\kappa\le1/32$. The total $s$ is comparable to $q$ for sufficiently
large $m$. Give each representative an independent fair sign.
For each representative $i$, independently set each edge from $i$
to a nonrepresentative in its group to the high endpoint with
probability $1/2+24.5\eps\theta_i$ and otherwise to the low endpoint.
Fix all other edges at the low endpoint.

Consider the isolated probability at representative $i$, averaged
over the random edges given all signs. With the other signs fixed,
flipping its own sign from minus to plus increases this mean by at
least
\[
                    49\eps\cdot 0.048=2.352\eps .
\]
Indeed couple the changed bits by the same uniforms and sum
\eqref{eq:first}. Changing all other signs affects at most
$\kappa m^2$ nonincident edges in this group, each with disagreement
probability $49\eps$. By \eqref{eq:second}, the change in mean
is $O(\kappa\eps)$. Choose $\kappa$ so that this is at most $0.03\eps$.
The ranges of the two conditional means as the other signs vary
are therefore separated by at least $2.322\eps$.

Conditional on the signs, the sum of squared bounds on the effects
of individual edges on this probability is $O(1/m)$ by
Lemma~\ref{lem:sens}. The bounded differences inequality gives
deviation at most $0.02\eps$ from the conditional mean at all
representatives with probability at least $0.99$ under \eqref{eq:wide}.
Indeed the failure bound per site is $2\exp(-c_2m\eps^2)$ for some
absolute $c_2>0$, by exposing the independent edges one at a time
and applying Hoeffding's exponential bound to the martingale increments.
An estimator satisfying \eqref{eq:joint} recovers all signs with
probability at least $0.94$ by thresholding midway between the ranges,
since
\[
                    2(9/8+0.02)<2.322 .
\]
These thresholds depend on the prior and can be computed for free.
Lemma~\ref{lem:signs} gives a cost $\gtrsim q\eps^{-2}\log(q+1)$.

Since $q\le m^2$, the boundary value
$\eps_0=\sqrt{C_0\log(q+1)/m}$ is at most $0.02$ for sufficiently
large $m$. For $\eps<\eps_0$ keep the same public data. The interface
bound still holds at $\eps_0$ and the finer estimates also meet the
coarser requirement. Applying the preceding lower bound at $\eps_0$
gives $\gtrsim qm$. Together the two cases give
$q\min\{m,\Lambda_q\}$ up to a constant.

\subsection{Testing one sign per group}\label{sec:groups}

Choose one target per group. In that group use all edges not incident
to the chosen target, with one common sign controlling their biases
$1/2+K_0\eps\theta_j$. Fix the incident edges. By \eqref{eq:second}
the sum of the minimum endpoint increments is bounded below by
an absolute positive constant. Choose a fixed $K_0\ge1$ large enough
that the conditional means for opposite signs differ by at least
$4\eps$, and first suppose $\eps\le1/(4K_0)$. No other sign affects
this isolated mean. The sum of squared effects is now $O(m^{-2})$.
Hence if $m^2\eps^2\ge C_3\log(b+1)$ with large enough $C_3$, the
same argument recovers all $b$ signs with probability at least $0.94$.
This costs $\gtrsim b\eps^{-2}\log(b+1)$. Below that boundary use
monotonicity as before, giving $\gtrsim bm^2$. Above $1/(4K_0)$
the row bound covers the required term. Indeed
$\Lambda_b\le (4K_0)^2\log(m+1)\le m$ for sufficiently large $m$,
and $q\ge b$ implies $\Lambda_q\ge\Lambda_b$.
This accounts for the cost of testing one sign per group.

\subsection{Distinguishing responses to the same edges}\label{sec:probe}

There is one further cost. Several target rows may use the same
nonincident edges in different ways. To show that the resulting
logarithm is necessary, we encode a single hidden index in those
edges. The rows are fixed in advance and can even be disclosed to the
algorithm. The index specifies which one of the rows will respond.

\begin{lemma}[Averaging the weights]\label{lem:average}
In an isolated group let the upper triangular coefficients be independent
random variables in $[0.05,0.75]$, allowing constants. Put $M=\E A$
and let $x$ solve $x=f(Mx)$ componentwise. If $U$ is the vector of
magnetisations conditional on the weights, then
\[
                        \|\E U-x\|_\infty=O(1/m).
\]
\end{lemma}
\begin{proof}
The fixed point exists and is unique by contraction. Exposing the
independent edges one at a time and using Lemma~\ref{lem:sens} bounds
$\Var U_v$ by a constant times $m/m^2+m^2/m^4=O(1/m)$,
by summing the squared oscillations of the martingale differences.
For $Y_i=(AU)_i$ we have
\[
    |\E Y_i-(M\E U)_i|
      \le m^{-1}\sum_{v\ne i}|\Cov(a_{iv},U_v)|=O(1/m).
\]
Indeed resampling just $a_{iv}$ changes $U_v$ by $O(1/m)$ and
makes the new $U_v$ independent of the original $a_{iv}$. Also
$\|Y_i-(M\E U)_i\|_2=O(m^{-1/2})$. Split the difference into
$((A-M)\E U)_i$, whose summands are independent within this row,
and $(A(U-\E U))_i$, using $|A_{iv}|\le c/m$ and the triangle
inequality for the second term. Taylor's formula and
Lemma~\ref{lem:mf} now give $\E U=f(M\E U)+O(1/m)$ in sup norm.
Contraction gives the result.
\end{proof}

Fix a group with $q_j\ge4$ and put
$k=\min(q_j,\lfloor\sqrt m\rfloor)$. Choose $k$ targets as rows $R$,
a disjoint set $C$ of $p$ columns, where $p$ is the largest power of
two at most $m/2$, and put $W=G_j\setminus(R\cup C)$. Thus $p>m/4$
and $|W|\ge3m/8$ for large $m$. Other requested sites may be in
$C$ or $W$. Choose $k$ balanced, mutually orthogonal sign vectors
$w_r$ on $C$, for instance nonconstant characters of the binary
cube of size $p$. On row--column edges set
\[
                  a_{rv}=0.40+0.35w_r(v).
\]
Choose a uniform hidden index $a$ in $R$. For each edge from $v\in C$
to $W$, independently given $a$, use the high endpoint with probability
$1/2+\xi w_a(v)$, where $0<\xi\le1/4$. All unspecified coefficients
are $0.05$. Only the column--$W$ edges carry information on $a$.
Figure~\ref{fig:orthogonal} illustrates the two sets of edges.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=0.55cm,y=0.55cm]
\node[ink,font=\small\bfseries] at (3.5,1.65) {Fixed target rows};
\node[ink,font=\small\bfseries] at (14.9,1.65) {Hidden perturbation};
\foreach \row/\d in {0/1,1/2,2/4,3/1}{
 \node[left,ink,font=\small] at (-0.62,-\row) {$w_{\the\numexpr\row+1\relax}$};
 \foreach \col in {0,...,7}{
  \pgfmathtruncatemacro{\sg}{mod(floor(\col/\d),2)}
  \ifnum\row=3 \pgfmathtruncatemacro{\sg}{mod(\col+floor(\col/2),2)}\fi
  \ifnum\sg=0
   \fill[teal!75] (\col-0.45,-\row-0.45) rectangle (\col+0.45,-\row+0.45);
   \node[white] at (\col,-\row) {$+$};
  \else
   \fill[ink!10] (\col-0.45,-\row-0.45) rectangle (\col+0.45,-\row+0.45);
   \node[ink] at (\col,-\row) {$-$};
  \fi
 }
}
\draw[rust,line width=1.15pt] (-0.53,-1.53) rectangle (7.53,-0.47);
\draw[->,rust,thick] (11.0,-1)--(7.85,-1);
\foreach \col in {0,...,7}{
 \pgfmathtruncatemacro{\sg}{mod(floor(\col/2),2)}
 \ifnum\sg=0
   \fill[teal!75] (11+\col-0.45,-1.45) rectangle (11+\col+0.45,-0.55);
   \node[white] at (11+\col,-1) {$+$};
 \else
   \fill[ink!10] (11+\col-0.45,-1.45) rectangle (11+\col+0.45,-0.55);
   \node[ink] at (11+\col,-1) {$-$};
 \fi
}
\node[font=\small,ink] at (14.5,-2.45) {$\Pr(\text{high})=\tfrac12+\xi w_2(v)$};
\node[font=\small,ink] at (3.5,-4.15) {Edges from $R$ to $C$};
\node[font=\small,ink] at (14.5,-4.15) {Edges from $C$ to $W$};
\end{tikzpicture}
\caption{Four possible indices on eight columns. On the left, plus
and minus mean high and low coefficients. On the right, each sign
changes the bias of all edges from one column to $W$. For hidden
index 2 the perturbation is orthogonal to the other three patterns.
No edge touching a displayed target is random.}
\label{fig:orthogonal}
\end{figure}

\begin{lemma}[Response at the selected row]\label{lem:orthogonal}
Let $M^a$ be the mean interaction matrix given index $a$,
and $x^a=f(M^a x^a)$. For all sufficiently large $m$ and all
$a\ne d$ in $R$,
\[
                      x^a_a-x^d_a\ge c_4\xi
\]
for an absolute $c_4>0$, uniformly down to arbitrarily small $\xi$.
\end{lemma}
\begin{proof}
First omit $R$ and solve the fixed point equation on $B=C\cup W$
with the same denominator $m$. Call the answer $y^a$.
On $W$ it is constant independently of $a$. On $C$ it takes values
$y_+,y_-$ according to $w_a$, since the sign vectors are balanced
and the reduced equations are invariant under relabelling.
All coordinates lie in $[1/4,1]$ by iteration. Write
$\Delta_y=y_+-y_-$. Subtracting the two column equations gives
\[
      \Delta_y=t\left(-\frac{0.05}{m}\Delta_y+
                         \frac{1.40\xi}{m}\sum_{u\in W} y^a_u\right),
                 \qquad 0.4\le t\le1 ,
\]
because $\sech^2(h+0.75)>0.4$. Thus $\Delta_y\gtrsim\xi$ and
$y^a_C-y^d_C=\tfrac12\Delta_y(w_a-w_d)$.

It is important to bound the effect of restoring the rows on a
\emph{difference} of solutions. An absolute perturbation of order
$k/m$ could exceed the signal. Set $\rho=k/m$ and use the induced
sup norm for matrices. Contraction gives
\[
 \|x^a_B-y^a\|_\infty\le3\rho,\qquad
 \max\{\|x^a-x^d\|_\infty,\|y^a-y^d\|_\infty\}\le6\xi ,
\]
since $\|M^a-M^d\|_\infty\le1.4\xi$. Write $H^a=M^a_{BB}$,
$K=M^a_{BR}=M^d_{BR}$, and use $\Delta$ for the difference between
indices $a,d$. The subtracted equations are
\begin{align*}
 \Delta x_B&=D_x(H^a\Delta x_B+(\Delta H)x^d_B+K\Delta x_R),\\
 \Delta y&=D_y(H^a\Delta y+(\Delta H)y^d).
\end{align*}
Here the diagonal entries of $D_x,D_y$ are averages of $f'$ along
the corresponding intervals of inputs. The two endpoints in the full
equations differ from their reduced counterparts by at most
$0.75(3\rho)+0.75\rho=3\rho$. Hence $\|D_x-D_y\|_\infty\le6\rho$.
For $z=\Delta x_B-\Delta y$ the second subtraction gives
\[
 (I-D_xH^a)z
 =D_x\big((\Delta H)(x^d_B-y^d)+K\Delta x_R\big)
  +(D_x-D_y)\big(H^a\Delta y+(\Delta H)y^d\big).
\]
Here $\|\Delta H\|_\infty\le1.4\xi$ and $\|K\|_\infty\le0.75\rho$,
so both terms on the right are $O(\rho\xi)$. The inverse on the
left has norm at most four, giving $\|z\|_\infty=O(\rho\xi)$.
In the input to row $a$, the contributions of the other rows are
also $O(\rho\xi)$ in the difference. The remaining difference is
therefore
\[
 \frac{\Delta_y}{2m}\sum_{v\in C}(0.40+0.35w_a(v))(w_a(v)-w_d(v))
       +O(\rho\xi)
       =\frac{0.35p}{2m}\Delta_y+O(\rho\xi).
\]
The main term is bounded below by a positive constant times $\xi$,
while $\rho\le m^{-1/2}$. Applying $f$ proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:joint}]
We prove the additional lower bound
\begin{equation}\label{eq:within}
                    \sum_j\min\{m^2,\Lambda_{q_j}\}.
\end{equation}
For groups with fewer than four targets their contribution to
\eqref{eq:within} is covered by the bound for testing one sign per group. For the
others apply the construction independently with
\[
  \eps_j=\max\{\eps,\sqrt{C_5\log(k+1)}/m\},
                   \qquad \xi_j=K_1\eps_j .
\]
Choose $K_1$ large enough that $c_4 K_1/2\ge6$, then $C_5$
sufficiently large. We may assume $\eps\le1/(4K_1)$, since at
coarser accuracy \eqref{eq:within} is $O(q)$, covered by the
row bound. For sufficiently large $m$ the construction has
$\xi_j\le1/4$ uniformly.

Conditional on its index, the expected isolated probability vector
on $R$ is within $\eps_j/4$ of $(\one+x^a_R)/2$ by
Lemma~\ref{lem:average}, since $m\eps_j\ge\sqrt{C_5\log(k+1)}$. No random edge touches $R$. Hence the
squared bounded differences sum for each probability on $R$
is $O(1/m^2)$ by \eqref{eq:second}. With probability at least $0.99$
in this group the $k$ isolated probabilities lie within $\eps_j/2$
of their conditional expectations, by the choice of $C_5$.
Combining with \eqref{eq:slack} and \eqref{eq:joint}, the output
is within $2\eps_j$ of the centre for its true index with probability
at least $0.94$. By Lemma~\ref{lem:orthogonal} these centres are
separated by at least $6\eps_j$ in sup norm. Nearest-centre
decoding recovers the index. Only marginal success for this group
is needed here.

Compare the joint law of the indices, private coins and transcript
with the law in which the bits in just this group are unbiased,
keeping the same independent indices. Under the latter law the
decoder succeeds with probability $1/k$. If $N_j$ counts fresh
queries of these bits, the relative entropy of the two laws satisfies
\[
        0.94\log k-\log 2\ \le\ D_{\rm KL}\ \le\
                               4\xi_j^2\,\E N_j .
\]
For the first inequality retain only the success event and use the
binary entropy bound $\log 2$. For the second factor the transcript
likelihood as in Lemma~\ref{lem:signs}. Conditional on the indices,
each fresh answer in this group contributes at most $4\xi_j^2$
by $\log z\le z-1$, and all other likelihood factors cancel.
There are finitely many fresh answers. Thus
$\E N_j\gtrsim\min(m^2,\eps^{-2}\log(q_j+1))$, since
$\log k\asymp\log(q_j+1)$. All expectations here use the same
original prior, so they add.

Finally $\log(bq_j+1)$ is between the maximum and the sum of
$\log(b+1)$ and $\log(q_j+1)$. Combining \eqref{eq:within} with
the two previous lower bounds proves the theorem.
\end{proof}

\begin{corollary}[A fixed interface]\label{cor:fixed}
For sufficiently large equal groups with $b\le m$, both query orders
remain valid at every precision in \eqref{eq:risk} if
$\eta\le 3/(4m)$, with a public exterior.
\end{corollary}
\begin{proof}
For $\eps\ge12/m$ the results already apply. At $\eps=12/m$
both costs are at least a constant times $bm^2$ by their group terms.
For smaller $\eps$ use monotonicity for the lower bounds. Reading
all the internal pairs suffices for the upper bounds since the
remaining data are public. Both right-hand sides stay of order $bm^2$.
\end{proof}

%% file: comparison.tex
\section{When is a shared computation faster?}\label{sec:comparison}

Theorems~\ref{thm:scan} and~\ref{thm:queries} measure different
resources. One heat-bath update can read several weights. Conversely,
once the input is known, an algorithm of zero additional query cost
can still take exponential time. We compare implementations on a
fixed graph. First we ask when several targets in one group can
profitably reuse a sampled column, the strategy behind
Theorem~\ref{thm:queries}. We keep the answers fixed and vary
only the locations. We then change the number of targets and compare
the two error criteria on the same input.

\subsection{Instance and estimators}

Use eight groups of $m=512$ ordinary vertices, one gateway per
group and one common vertex, making $n=4105$. The ordinary fields
are $\atanh(1/4)$. All other fields vanish. A gateway interacts
with every ordinary vertex in its group at strength $c/m$,
$c=0.75$, and with the common vertex at strength $\atanh(1/16)$.
Each group has two types of sizes 128 and 384. The ordinary pairs
have $mJ=0.75$ within type and $0.05$ across types. The estimators
can look up pair weights and have no access to the type labels.
Their budgets use bounds valid for all ordinary coefficients in
$[0.05,0.75]$.

The required error is $0.02$ in plus probabilities. The interface
at the ordinary vertices is $0.75/512$, slightly above $0.02/16$.
We use separate finite bounds for these runs in
Appendix~\ref{sec:cert}. To compute reference marginals for
evaluation only, we sum over the two plus counts and the gateway
sign $s$ in each group. If $x,y$
are the spin sums of the two types, the binomial multiplicities
multiply the exponential of
\[
 h(x+y)+\frac{0.375(x^2+y^2)+0.05xy+0.75s(x+y)}{m}
\]
up to a common factor. The gateways and centre then form a star.
We evaluate these exact finite sums in double precision. Neither the
estimators nor the scan design use the resulting probabilities.

The practical randomised direct estimator uses a short walk for a
linear system, a classical Monte Carlo method \cite{Rosca}. Its output
approximates a magnetisation with controlled bias. It serves a
different purpose from the exact coin of Appendix~\ref{sec:sampler},
whose constants can be very large. In one group write $A=(a_{iv}/m)$
as before and let
\begin{equation}\label{eq:linear}
 \beta=0.787,\qquad \alpha=0.26+(0.31\beta c-0.45)/m,\qquad
     L=\alpha\one+\beta A L.
\end{equation}
The coefficients come from approximating $\tanh(h+y)$ by
$0.26+0.787y$ on $0\le y\le 0.4725$. The intercept also accounts
for the estimated gateway magnetisation $0.31$ and the midpoint
$-0.45/m$ of the nonlinear residual interval. Appendix~\ref{sec:affine}
bounds the resulting bias. Since $\beta c<1$, the system is
contractive.

At site $i$, choose an ordinary
site $v$ uniformly in its group, including $i$ itself. With probability
$\beta a_{iv}$ continue from $v$. Otherwise stop and return
$\alpha/(1-\beta a_{iv})$. Write $Y_i$ for the terminal value.
The first step gives $\E Y_i=L_i$. We compare two ways of making
$P$ independent draws per output.
\begin{description}
\item[Separate walks.] Start $P$ walks at each requested site.
\item[Shared walks.] In each occupied group make $P$ independent
pairs $(I,Y_I)$ with $I$ uniform. For every target $i$ there use
the average of
\begin{equation}\label{eq:shared}
                         Z_i=\alpha+\beta a_{iI}Y_I .
\end{equation}
\end{description}
The shared estimator follows the column sampling step of
Section~\ref{sec:share}. There, one uniform column and its exact
spin serve every stored target row. Here the walk supplies a bounded
estimate of the column magnetisation, and we read only the entries
of the sampled column needed in \eqref{eq:shared}.

One can generate the proposed continuation before deciding whether to
take the first step. Conditional on this proposal, the mean of the
separate walk is exactly $Z_i$. Thus sharing preserves the expectation
and weakly reduces each variance. Computing the proposed continuation
even when it will be discarded has a cost.

\subsection{A controlled change of locations}\label{sec:locations}

Count an edge lookup every time it is made, including repeated reads.
Self proposals require none. Put $s_0=1-1/m$. The expected number
$r_i$ of lookups for one walk started at $i$ solves
\[
                      r=s_0\one+\beta A r.
\]
Let $\bar r_j$ be its group average. For ordinary targets the
expected counts for separate and shared walks are respectively
\[
              P\sum_{i\in S}r_i,\qquad
              P\left(qs_0+\sum_{j=1}^b\bar r_j\right).
\]
When the overall target type proportions are the population
proportions, all groups here have the same $\bar r$, and the shared
method saves lookups precisely when
\begin{equation}\label{eq:break}
                    q/b>\bar r/(\bar r-s_0).
\end{equation}
For types of sizes $n_1=128$ and $n_2=384$ the two distinct values
of $r$ solve
\[
 r_l=s_0+\frac{\beta}{m}
       \big(0.75(n_l-1)r_l+0.05n_{3-l}r_{3-l}\big),\qquad l=1,2 .
\]
This gives $\bar r\approx1.66456$ and a
threshold of approximately $2.4974$ targets per occupied group.

Index vertices and groups from zero. In group $j$ assign type one
when $i+j$ is divisible by four. Request the first $8/b$ ordinary
vertices from each of the first $b$ groups. For all four values of
$b$ the list contains two vertices of type one and six of type two.
Permuting groups and matching types preserves the law, so even the
multiset of answers is unchanged. Table~\ref{tab:matched} shows
that the order of the two running times reverses.

\begin{table}[htbp]
\centering
\caption{Eight targets with the same multiset of answers and $P=64$. Counts
are expectations. Times are medians in microseconds. The final column
counts batches in which the shared method was faster.}
\label{tab:matched}
\begin{tabular}{@{}rr rr rr r@{}}
\toprule
 & & \multicolumn{2}{c}{Edge lookups} & \multicolumn{2}{c}{Time ($\mu$s)}&\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$b$ & $q/b$ & Separate & Shared & Separate & Shared & Wins\\
\midrule
1&8&852.3&617.5&4.583&1.000&51/51\\
2&4&852.3&724.1&4.563&1.584&51/51\\
4&2&852.3&937.1&4.542&2.750&51/51\\
8&1&852.3&1363.3&4.583&5.105&0/51\\
\bottomrule
\end{tabular}
\end{table}

At two targets per group the shared method makes more lookups yet
takes less time. A lookup in the first step of \eqref{eq:shared}
needs no continuation coin. In particular \eqref{eq:break} predicts
a change in references, with a different crossover in elapsed time.

We timed all eight jobs in one process in independently shuffled order
in each of 32 rounds per batch, then took the median of the 51 batch
medians. An initial measurement using separate processes was noisy.
For example, at $b=8$ it gave $21.92$ and $6.33$ microseconds,
respectively, reversing the timing conclusion. We report the full
interleaved design, including its first batch, to limit the effects
of run order. The analytical counts do not use the timings.

\subsection{From one site to all sites}

For a second comparison relabel type one by
$(53i+17j+1)\bmod512<128$. Use the first one or 128 sites in group
zero, or request the entire graph including the gateways and centre.
Table~\ref{tab:times} compares a uniform scan, a focused scan with
burn-in, the two walk methods with $P=64$, and a deterministic
iteration using every ordinary pair in the selected groups. Each is given a sufficient budget for \eqref{eq:risk}.
The focused scan is selected by a finite search using the bounds
of Appendix~\ref{sec:cert}. This implementation has a different
allocation grid from the asymptotic construction \eqref{eq:allocation}.

\begin{table}[htbp]
\centering
\caption{Coordinatewise error at most $0.02$ in root mean square.
All entries are median times in microseconds. The last request
includes the eight gateways and the centre.}
\label{tab:times}
\begin{tabular}{@{}r rr rrr@{}}
\toprule
 &\multicolumn{2}{c}{Heat bath ($\mu$s)}&
 \multicolumn{3}{c}{Direct ($\mu$s)}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}
Outputs & Uniform & Focused & Separate & Shared & All pairs\\
\midrule
1 & $419\,230$ & $5\,232$ & $0.54$ & $0.92$ & $1\,477$\\
128 & $416\,230$ & $44\,085$ & $80.94$ & $6.63$ & $1\,553$\\
4105 & $447\,091$ & $493\,335$ & $2\,244$ & $141$ & $11\,181$\\
\bottomrule
\end{tabular}
\end{table}

For a single target the focused scan is about 80 times faster than
uniform updates. For the entire graph it is slower despite using
slightly fewer updates. In each row a direct estimator is faster
than either scan. The methods use sufficient budgets, which may
have very different slack. The times measure these implementations
at those budgets.

\subsection{Requiring all answers to be accurate at once}\label{sec:confidence}

With $P=64$, shared walks met the coordinatewise error requirement
by the bound in Appendix~\ref{sec:affine}. Yet only 5 of 48 runs
achieved absolute error at most $0.02$ at all 4105 sites.
Table~\ref{tab:joint} uses budgets that guarantee success probability
at least $0.95$ for the entire list, as required by \eqref{eq:joint}.

\begin{table}[htbp]
\centering
\caption{Simultaneous accuracy at all 4105 sites. Walk counts are
per group. Times are medians over 12 runs per method.}
\label{tab:joint}
\begin{tabular}{@{}lrr@{}}
\toprule
Method & Budget & Time ($\mu$s)\\
\midrule
Shared walks, uniform starts & 6144 walks & $14\,163$\\
Same draws, grouped by column & 6144 walks & $1\,771$\\
Five walks from each column & 2560 walks & $1\,189$\\
Deterministic, all pairs & 6 iterations & $5\,928$\\
\bottomrule
\end{tabular}
\end{table}

The first speedup is purely computational. Adding walk values by
starting column before forming the inner products preserves every
output. The next improvement comes from the sampling design. With
the same number of walks from each column, the starting location
no longer contributes to the variance of a row estimate. This reduces
the sufficient budget. The deterministic iteration also uses its
shorter sufficient budget. Appendix~\ref{sec:budget} derives the walk
counts without using the observed success fractions.

\paragraph{Timing protocol.}
We used C++17 with Apple clang 21, optimisation level 3 and floating
point contraction disabled on macOS arm64. Timings include allocation
and run length selection for the scans, initialisation, random draws,
updates and output construction. Direct sample counts were fixed
in advance. We excluded building the input oracle, process startup,
scoring and the separate checks of sufficient budgets.
Table~\ref{tab:times} uses four runs per scan, alternating between
all minus and all plus, and nine runs of the deterministic method.
Each walk method has 128 runs for the shorter lists and 48 for the
full list. The additional
simultaneous runs on the full graph used 12 trials per method.
The small number of scan repetitions warrants caution about modest
timing differences.

%% file: questions.tex
\section{What remains of the location effect?}\label{sec:questions}

Two lists of the same length can impose quite different costs even
when their answers coincide. In Theorem~\ref{thm:scan} the price of
forgetting the initial state is paid once per occupied group.
In Theorem~\ref{thm:queries} a different saving occurs when entire
target rows are available. One sampled column can then be reused in
all these rows. This distinction suggests two questions.

\begin{problem}[Schedules using the current configuration]
Suppose the estimator is the unweighted average over one common
deterministic time interval after a deterministic burn-in. Allow the
next update site to depend on the current configuration, subject
to invariance of the Gibbs law for the resulting Markov kernel.
Does the lower bound of order $q\eps^{-2}+V\log(1/\eps)$ persist
on the homogeneous groups of Section~\ref{sec:intro}?
\end{problem}

Conditioning on this schedule may reveal information about the update
coins. Both the holding-interval argument and the lower bound on
persistent disagreements used their independence. Restricting the
readout remains important. A designer given the instance and arbitrary
data-dependent convex weights could compute a marginal by enumeration
and realise the desired average as soon as both spins have appeared.

\begin{problem}[The effect of similar rows]
Suppose all target rows in a group are given. Can the additional
query cost for simultaneous accuracy be characterised by a measure of
the diversity of those particular rows?
\end{problem}

If there are $d$ distinct rows on the non-target sites, and target
sites of each type are interchangeable under permutations preserving
the given data, it suffices to estimate one representative of each
type. Section~\ref{sec:probe} gives a family of orthogonal patterns
after centring, for which the logarithmic cost persists even when
the rows are free. Approximate symmetries between these extremes
are relevant when choosing which outputs should share samples.

%% file: sampler.tex
\section{An exact spin with unequal couplings}\label{sec:sampler}

\begin{lemma}\label{lem:sample}
In the isolated group of Section~\ref{sec:queries}, a specified spin
can be drawn exactly with an absolute bound on the expected number of
edge queries. The procedure terminates almost surely.
\end{lemma}

We use the reduction of Liu, Wang, Yin and Zhou
\cite[Definitions~3.3--3.4 and Theorem~3.5]{LWYZ}. Their construction
for a common Ising interaction supplies the path recursion, the
rescaled coins and the sensitivity argument
\cite[Section~5, equations (7)--(8), Algorithm~6 and Lemma~5.2]{LWYZ}.
For unequal, signed interactions we select neighbours at a common
rate and adjust the test using only the selected weights. We also
check that occurrences of a leaf still have a common direction of
influence.

Here is the form of their reduction that we use. Suppose a family
of unknown coin probabilities lies in $[b_0,1-b_0]$ for a fixed
positive rational $b_0$. An exact reduction to independent calls
to this family has call count $T$ with $\E T^2\le M_0^2$, for an
integer $M_0\ge1$. Its sensitivity is the expected sum over calls
of the total variation distance between the two output laws obtained
by fixing the next answer to zero or one conditional on the history
up to that call. Future calls use the true biases. If the sensitivity
is at most $1/4$, an independent approximation with error at most
$b_0/(256M_0^2)$ in total variation suffices for exact generation.
For fixed $b_0,M_0$, bounded expected work outside the calls and
bounded expected work for the approximation give bounded expected
work for exact generation.

To see the scope of this application, take a product of binary
variables, one for each path below, with the prescribed coin biases.
Pinning any other variables leaves a free coordinate unchanged. Thus
a reduction for all these coins gives a reduction for every pinning
by always querying the corresponding unpinned product. This realises
the path-indexed reduction of \cite[Section~5.1]{LWYZ}. The product
only specifies oracle laws. Algorithms~1--2 of \cite{LWYZ} use the
approximation and the reduction as subroutines and do not read a
table of biases. We charge only edge queries, as in
Section~\ref{sec:intro}. The two possible answers give the sensitivity
threshold $1/(2\cdot 2)$ and the accuracy $b_0/(64\cdot 2^2M_0^2)$.

\begin{proof}
Give the vertices an order. Use the full list of $m-1$ neighbours
including zero couplings. Let $\Delta=m$, $\delta=1/4$ and
\[
 \alpha=\frac{\Delta-2+\delta}{\Delta-\delta},
 \qquad \beta_e=e^{2J_e},\qquad
 A_e(x,y)=
 \begin{cases}\beta_e & x=y,\\1&x\ne y.\end{cases}
\]
Since $(\Delta-1)|\tanh J_e|\le1-\delta$, we have
$\alpha\le\beta_e\le\alpha^{-1}$. The factors $A_e$ only rescale
the partition function.

\paragraph{A product of conditional ratios.}
Index a subproblem by a simple path $s$ ending at $v$. Remove each
earlier vertex $u$ of the path. In its interactions with remaining
vertices $i$, substitute spin minus at $u$ if $i$ precedes the
successor of $u$ in the vertex order, and plus otherwise.
In this appendix $p_s$ denotes the probability of \emph{minus} at
$v$ in this subproblem. In the odds of minus against plus, the
external field contributes the factor $e^{-2h}<1$. Complementing
the root coin gives the plus indicator used in the main text.
For a neighbour $i$ already removed let $B_i$ be its substituted
spin in the interaction with $v$. For a free neighbour let $B_i$
have minus probability $p_{si}$ for the extended path. With
$d_v=m-1$, write
\[
 R_e(B)=A_e(-,B)/A_e(+,B),\quad
 \lambda_v=\alpha^{-d_v}e^{-2h},\quad
 P_s=\prod_{i\ne v}\E[\alpha R_{vi}(B_i)] .
\]
Then $p_s/(1-p_s)=\lambda_vP_s$. Indeed, delete $v$ and switch
its incident factors from the plus to the minus substitution one
at a time in vertex order. Each ratio of partition functions is the
expectation of $R_{vi}$ just before that change, precisely the law
specified above. The product comes from telescoping.

\paragraph{Reading only selected edges.}
Independently select each neighbour with probability $1-\alpha^2$.
On a selected edge read the coefficient, draw $B_i$ independently
and pass the test with probability
\[
                  \frac{\alpha R_{vi}(B_i)-\alpha^2}{1-\alpha^2}.
\]
This lies in $[0,1]$. Unselected edges always pass. The chance of
passing all tests is $P_s$. The common lower endpoint $\alpha$
makes both the choice of neighbours and $\lambda_v$ independent
of unread weights.

Set $\pi_v=2\lambda_v/(1+2\lambda_v)$ and use the family of coins
with biases
\[
                x_s=p_s/\pi_v
                  =\frac{(\lambda_v+1/2)P_s}{1+\lambda_vP_s}.
\]
Take $K$ to be the sum of a fair bit and the number of successes
before the first failure in independent trials of probability
$\lambda_v/(1+\lambda_v)$, independently of the bit.
Return one if at least one of $K$ independent tests of $P_s$ succeeds.
The failure probability is $(1-P_s/2)/(1+\lambda_v P_s)=1-x_s$.
A child spin is minus if independent coins of biases $\pi_i$ and
$x_{si}$ both return one.

We have $\alpha^{-\Delta}\le(\Delta/(\Delta-2))^\Delta\le27$,
so $\lambda_v\le27$ and $P_s\ge1/729$. Thus $x_s\ge P_s/2$ and
$1-x_s\ge\Prob(K=0)\ge1/56$. Take $b_0=1/1458$.
At depth $t$ stop the recursion and call the true coins. Perform
all tests even if the result is already determined. The second
moment of $K$ is uniformly bounded, as is that of the number of
selected neighbours in a test, a binomial of mean at most four.
Hence the total number $Z$ of selections in the $K$ tests has
uniformly bounded second moment. At most $Z$ child calls follow.
If the second moment of the leaf count of each child is at most $A$,
the conditional second moment of their sum given the selections is
at most $Z^2A$ by Cauchy--Schwarz. Induction gives a uniform bound
at each fixed depth, and summing expected selections over these
levels bounds the expected number of edge queries. Selection can use the
distinct indices among a Poisson number of uniform indices of mean
$-2d_v\log\alpha$. The path determines all substitutions before any
edge values are needed.

\paragraph{Sensitivity.}
With the test uniforms fixed, a selected edge test is constant or
monotone in its child bit in a direction fixed by that edge.
Products of tests and the final disjunction are monotone. Thus every
occurrence of a given path $r$ at depth $t$ has the same direction
of influence $e_r\in\{-1,1\}$, even if a different path to the same
vertex has the opposite direction. The order of calls is independent
of their answers. Conditional on a history, the two continuations
can use the same randomness and differ in only the prescribed
direction. Their total variation distance is the probability of
a change. Consequently the sensitivity equals the derivative at zero
of the root output probability when the independent leaf biases
are changed to $x_r+ze_r$. Indeed differentiating the product law
one occurrence at a time sums these change probabilities. The leaf
count dominates the absolute difference quotient by coupling,
permitting the average over random trees.

For a free child of minus probability $p$ put $A=R_{vi}(+)$,
$B=R_{vi}(-)$. The product identity yields
\[
 \left|\frac{\partial\logit p_s}{\partial\logit p}\right|
 =\frac{|B-A|p(1-p)}{A(1-p)+Bp}
 \le\frac{|\sqrt B-\sqrt A|}{\sqrt B+\sqrt A}
 =|\tanh J_{vi}|\le\frac{1-\delta}{\Delta-1}.
\]
The inequality follows by squaring $\sqrt A(1-p)-\sqrt Bp$.
At leaves the derivative of $\logit(\pi_i x)$ is at most $2/b_0$
on $[b_0,1-b_0]$ since $\pi_i\le1$. At the root the reverse
derivative is $x_s(1-p_s)\le1$. The root has at most $\Delta$
children in the product identity and subsequent vertices at most
$\Delta-1$. Thus the derivative in any direction of sup norm at most
one is bounded by $(4/b_0)(1-\delta)^t$. The same bound along the
segment to fair leaf coins gives approximation error at most
$(2/b_0)(1-\delta)^t$.

First choose a fixed depth for sensitivity at most $1/4$ and bound
the second moment of the resulting call count by $M_0^2$.
Next choose a separate fixed depth for the fair-leaf approximation
to reach $b_0/(256M_0^2)$. The cited reduction gives exact $x_s$
coins. At the root an independent $\pi_v$ coin converts one such
coin into the required spin.
\end{proof}

%% file: certificates.tex
\section{Finite error bounds for the comparisons}\label{sec:cert}

Throughout this appendix $m=512$, $c=0.75$, $\tau=1/16$ and
$\eps=0.02$. We give the bounds for ideal independent coins. As
usual, a reproducible sequence of pseudorandom numbers is a device
for running the experiment, with no claim of statistical independence
for that particular sequence.

\subsection{Heat-bath budgets}

Let $x$ be the centre and $g_j$ the gateways. In this subsection the
block $B_j$ includes the $m$ ordinary sites and $g_j$. Let $C$ have
entry $c/m$ on distinct pairs in each block, $\tau$ on the bridges
$xg_j$, and zero elsewhere. These are valid upper bounds on changes
of conditional probabilities since a single flip has effect at most
$\tanh|J|$. The maximum row sum is $13/16$. Put
\[
 a=\frac{m}{m+c},\qquad l=\frac3{m+c},\qquad d=a+l,\qquad
 z=(1-8d\tau^2)^{-1}.
\]
For $W_i=(I-C)^{-1}e_i$, direct substitution gives
\begin{align*}
 W_x&=z\left(e_x+\tau\sum_{j=1}^8(ae_{g_j}+l\one_{B_j})\right),\\
 W_{g_j}&=ae_{g_j}+l\one_{B_j}+d\tau W_x,\\
 W_i&=ae_i+l\one_{B_j}+l\tau W_x\qquad(i\in B_j\setminus\{g_j\}).
\end{align*}
Use $H_i,R_i$ from Section~\ref{sec:update} with these full columns.
For a deterministic initial state the telescoping proof of
Proposition~\ref{prop:moving} now has zero conditional means.
The mean square error is bounded by
\begin{equation}\label{eq:finite}
               h_*^2+(D+T)R_i/T^2 ,
\end{equation}
where $h_*$ bounds the absolute bias. Always $h_*=H_i/T$ suffices.
For an ordinary target use instead $l\tau+\exp(-D p_0/4)$, with
$p_0$ the smallest scan probability in its block. Indeed couple to
a stationary start and bound the probability of a discrepancy at
the centre by one. Inside the block the resulting linear comparison
has fixed point $\tau(ae_{g_j}+l\one_{B_j})$. Above it the largest
positive excess contracts by a factor at most $1-p_0/4$ at each step.
For the full list use $\exp(-3D p_0/16)$ with the global minimum.

For a uniform scan set $D=0$. For the focused scan include the
uniform choice and the mixtures with masses $16/32$, $u/32$ and
$(16-u)/32$ uniform on the graph, the targets and the occupied
blocks respectively, $0\le u\le16$ integral. For the full list
replace the last set by the centre and all gateways.
For each allocation try $D=1+\lceil k/(\delta p_0)\rceil$ with
$k\in\{5,6,7,8,9,10,12\}$ and $\delta=1/4$ or $3/16$ as appropriate.
Use $0.368^k$ in place of $e^{-k}$. With maxima of $H_i,R_i$ over
the targets, solve \eqref{eq:finite} at equality to $\eps^2$ for
$T$, round up and add one. Omit nonpositive error margins. Minimise
$D+T$ over the candidates. The selected budgets in
Table~\ref{tab:times} are
\[
\begin{array}{r|r|rrr}
 \text{Outputs}&T\ \text{uniform}&u&D\ \text{focused}&T\ \text{focused}\\
 \hline
 1&10\,596\,296&4&28\,144&94\,597\\
 128&10\,596\,296&12&65\,671&937\,992\\
 4105&11\,354\,470&15&158\,198&11\,050\,786
\end{array}
\]
Duration counters at each site accumulate the sum between successive
updates. This exactly accounts for every post-update reading.

\paragraph{Cost of a single update.}
Even in a dense block we can avoid summing a row. Propose a spin $s$
from its field alone at an ordinary vertex, from the bridge alone at
a gateway, and uniformly at the centre. For the remaining interactions
let $D_s=\sum_v(-sJ_{iv}\sigma_v)_+$.
Accept with probability $\exp(-2D_s)$ and repeat on rejection.
Indeed $-2D_s=s\sum_v J_{iv}\sigma_v-\sum_v|J_{iv}|$ on these
interactions. This uses the exponential weighting principle of
\cite{Dughmi}. We give the particular coin procedure used here.
In a block one coin of bias $D_s$ needs only
one uniform internal neighbour and a coin of bias
$(-smJ_{iv}\sigma_v)_+$. For the centre, one may select a uniform
gateway and, if opposed, use a coin of bias $8\atanh(\tau)$.
The latter is obtained by drawing $k\ge0$ with probability
$(3/4)4^{-k}$ and accepting with probability
$(32\tau/3)(2\tau)^{2k}/(2k+1)$, by the power series.
In all cases $D_s\le 0.75$. Canonne, Kamath and Steinke
\cite[Algorithm~2]{CKS} use a parity test for a given rational
parameter. Here we have access to a coin of bias $D_s$ and can
perform the test without evaluating $D_s$. At stage $j=1,2,\ldots$,
first toss a coin of bias $1/j$. Only on heads toss a $D_s$-coin.
Continue if both succeed, using fresh coins at each stage. Let $K$
count the successful stages before the first failure. Since
$\Prob(K\ge j)=D_s^j/j!$, the probability that $K$ is even is
$\sum_{j\ge0}(-D_s)^j/j!=e^{-D_s}$. Accept the proposal if two
independent tests both return even counts.

A test reaches stage $j$ with probability $D_s^{j-1}/(j-1)!$.
Thus the expected number of stages is $e^{D_s}$, and the expected
number of $D_s$-coins is $\sum_{j\ge1}D_s^{j-1}/j!$, since only a
fraction $1/j$ of visits use one. Each proposal is accepted with
probability at least $e^{-1.5}$. This bounds the expected number of
lookups per update uniformly.

\subsection{Approximating the magnetisations}\label{sec:affine}

For the next argument call a block isolated when it retains the gateway
and deletes just the bridge. Let $u_j$ be that gateway's isolated
magnetisation. The operation $a\oplus b=(a+b)/(1+ab)$ adds fields
in magnetisation coordinates. Summing over the blocks shows that
the central magnetisation is $\bigoplus_j\tau u_j$. The full gateway
magnetisation is
\[
              u_j\oplus v_j,\qquad
              v_j=\tau\Big(\bigoplus_{k\ne j}\tau u_k\Big),
                   \qquad 0\le v_j\le7/256.
\]
Thus each block in the full model has an additional gateway field
$\atanh(v_j)$. This recursion follows directly by summing the factor
$1+\tau\sigma_x\sigma_{g_j}$.

The Taylor estimate of Lemma~\ref{lem:mf} holds throughout a block,
since the row sums of the absolute interactions are at most $c$
and each entry is at most $c/m$. For ordinary sites the tangent
argument still gives a residual in $[-0.9/m,0]$.
Even allowing a gateway mean of one, the largest ordinary mean $u$
satisfies $u\le f(c((1-1/m)u+1/m))$, giving $u<0.63$.
For an isolated gateway the residual also has the negative sign.
Indeed, if $X=c\sum_i\sigma_i/m$ over ordinary sites, spin reversal
gives $\Prob(X=y)/\Prob(X=-y)=\exp(2hmy/c)$. Given $|X|=y$, put
$t=\tanh(hmy/c)$. Then
$\E[\tanh X\mid |X|=y]=t\tanh y\le\tanh(ty)$.
As $ty=\E[X\mid |X|=y]\ge0$, a second use of concavity proves the
claim. In particular
\[
        0.17<\tanh(c/4)-0.9/m\le u_j\le\tanh(0.63c)<0.45 .
\]
Both the isolated and the full gateway means are within $0.20$ of $0.31$.

Let $U$ denote the ordinary magnetisations in either system.
On $[0,0.4725]$ we have
$|f(y)-0.26-\beta y|\le 0.0102$. This follows by testing the
endpoints and the interior critical point
$\atanh(\sqrt{1-\beta})-h$.
Using $0.31$ for the gateway mean and the midpoint $-0.45/m$ for the
ordinary residual, \eqref{eq:linear} gives
\begin{equation}\label{eq:walkerr}
  \|U-L\|_\infty\le e_m
       =\frac{0.0102+(0.45+0.20\beta c)/m}{1-\beta c}.
\end{equation}
Indeed the substitution gives at most the numerator as residual,
and $\|\beta A\|_\infty\le\beta c$.
The walk values lie in $[\alpha,\alpha/(1-\beta c)]$, an interval
of width less than $0.38$. Both methods have magnetisation error in
root mean square at most $\sqrt{e_m^2+0.19^2/P}$, below $0.03999$
at $P=64$.

The deterministic estimate starts with every value $0.44$ and applies
$y\mapsto f(Ay+0.31c\one/m)-0.45\one/m$ coordinatewise. After $k$
steps its error is at most $0.19c^k+4(0.45+0.20c)/m$, below $0.03999$
for $k\ge6$. We used twelve steps in Table~\ref{tab:times}.

For the full list estimate $u_j$ by $\tanh(c\bar Y)-0.45/m$.
Here $\bar Y$ is the sample average of walks from independent
uniform starts, reusing the continuations for shared walks, or the
average of the deterministic iterates. In the separate method use an
additional $P$ walks per group. For mean square error the same
magnetisation bound $e$ just obtained for ordinary sites applies to
$\bar Y$ as an estimate of the isolated ordinary mean, by the range
bound for random starts or the uniform deterministic bound.
The error at each isolated gateway is at most $ce+0.45/m$.
On $[0,1]^2$ each partial derivative of $\oplus$ is at most one.
The centre thus amplifies this bound by at most $8\tau$ and full
gateways by at most $1+7\tau^2<33/32$. These conclusions apply
in root mean square by the triangle inequality and also to deterministic
errors. Finally divide magnetisation errors by two.

\subsection{A simultaneous confidence budget}\label{sec:budget}

Put $s=0.03999-e_m$. For random starts Hoeffding's inequality and
a union bound over 4096 ordinary estimates and the eight gateway
input averages suffice if
\[
                     P\ge \frac{0.38^2}{2s^2}\log(40\cdot4105).
\]
The resulting bound on the gateway errors uses
$(33/32)(c\cdot 0.03999+0.45/m)<0.03999$. Summing the walk values by
column before taking the inner products in \eqref{eq:shared}
preserves the sums.

For equal numbers of independent walks from each starting site, $P$
is a multiple of $m$. Every term $\beta a_{iI}Y_I$ with $I$ fixed
now has range of width at most $0.38\beta c$. The average still
has the same expectation. For the isolated ordinary mean use the
larger width $0.38$ with the tolerance allowed by the gateway formula.
Set $s'=((32/33)\cdot 0.03999-0.45/m)/c-e_m$.
Splitting the failure budget in half gives the sufficient bound
\[
 P\ge\max\left\{
    \frac{(0.38\beta c)^2}{2s^2}\log(80\cdot4096),
    \frac{0.38^2}{2(s')^2}\log(80\cdot8)
 \right\}.
\]
The two chosen budgets, 6144 and 2560 respectively, exceed these
bounds.

\paragraph{Rounding.}
The direct methods use a grid of step $1/Q$ with $Q=2^{24}$.
The continuation coins use the rational coefficients exactly. Rounding
a terminal value, the intercept and the final average introduces at
most $4/Q$ error in a walk estimate. To evaluate the hyperbolic
tangent use the exponential of twice the absolute interaction field
(at most $1.5$), and field odds $5/3$ or $1$. The exponential series
through degree 20, with each term obtained from its predecessor by
rounding down at mesh $2^{-48}$, has error at most
$20e^{1.5}2^{-48}+e^{1.5}1.5^{21}/21!$. The resulting magnetisation
error including final truncation is less than $2/Q$.
Allowing $3/Q$ per deterministic step and contraction by $0.75$
gives accumulated error at most $12/Q$. A gateway then costs at most
$(0.75\cdot12+3)/Q$ before combination. Allow another $1/Q$ for each
division by 16 and each addition by $\oplus$. Even summing all eight
branches, $64/Q$ bounds the probability error from rounding, and
$0.03999/2+64/Q<0.02$.